\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={The Bradley-Terry Score Equations I: The Maximum Likelihood Degree},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\dlog}{\operatorname{dlog}}

\title[The Bradley--Terry score equations I]{The Bradley--Terry Score Equations I:\\ The Maximum Likelihood Degree}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 15, 2026}

\begin{document}

\begin{abstract}
In the Bradley--Terry model, item $i$ beats item $j$ with probability $\theta_i/(\theta_i+\theta_j)$. For a round
robin on $n$ items, the maximum likelihood degree of the model is the ordered Bell number $a(n-1)$: starting at two
items, the first five degrees are $1,3,13,75,541$. More generally, for any connected comparison graph, the number of
complex solutions of the score equations at a generic score vector depends only on the graph, and is the same for
every fixed choice of positive numbers of comparisons on its edges. We identify this number with the number of
bounded chambers of a hyperplane arrangement read off the graph, and express it as a sum of numbers of acyclic
orientations of the sign subgraphs with the normalised item as their only sink. So the maximum likelihood estimate is a rational function of the data exactly when
the comparison graph is a tree. Outside the polytope of attainable scores we exhibit a region of real score vectors
at which every complex solution is real, one in each bounded chamber. For the unit round robin, up to a reflection, the score map is the
expected-rank map of the Plackett--Luce model.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The model and its score map}
Fix $n\ge2$ items with strengths $\theta_1,\dots,\theta_n>0$, defined up to a
common factor. In the Bradley--Terry model \cite{BT,Zermelo} a comparison of
$i$ and $j$ is won by $i$ with probability $\theta_i/(\theta_i+\theta_j)$,
independently of all other comparisons. The expected number of wins of item $i$
in a unit round robin, where every pair is compared once, is
\begin{equation}\label{eq:W}
W_i(\theta)=\sum_{k\ne i}\frac{\theta_i}{\theta_i+\theta_k},\qquad \sum_{i=1}^nW_i(\theta)=\binom n2 .
\end{equation}
If item $i$ won $w_i$ of its $n-1$ comparisons, the likelihood of the outcome is
$\prod_i\theta_i^{w_i}\big/\prod_{i<j}(\theta_i+\theta_j)$, and its critical points
are the solutions of the score equations
\begin{equation}\label{eq:score}
W(\theta)=w .
\end{equation}
We call $W$ the \emph{score map}. It has a second reading. In the Plackett--Luce
model \cite{Luce,SW} with rates $\theta$, a random ranking of the items is built
by repeated choice in proportion to the rates, item $i$ precedes item $k$ with
probability $\theta_i/(\theta_i+\theta_k)$, and the expected position of item $i$ is
therefore $n-W_i(\theta)$. So $(n,\dots,n)-W$ is the expected-rank map of that
model.

Let $\Pi_n\subset\R^n$ be the permutohedron, the convex hull of the $n!$
rearrangements of $(0,1,\dots,n-1)$. It lies in the hyperplane
$\sum w_i=\binom n2$ and has dimension $n-1$.

\begin{proposition}[classical]\label{prop:real}
The score map is a real-analytic diffeomorphism from $\R^n_{>0}$ modulo scaling
onto the relative interior of $\Pi_n$.
\end{proposition}

Existence and uniqueness of the estimate go back to Zermelo and Ford
\cite{Zermelo,Ford}; see \cite{Hunter}. We include the short proof.

\begin{proof}
Put $u_i=\log\theta_i$ and $f(u)=\log\prod_{i<j}(e^{u_i}+e^{u_j})$, so that
$W=\nabla f$. Expanding the product, $f(u)=\log\sum_ac_ae^{\langle a,u\rangle}$,
where $a$ runs over the score vectors of the tournaments on $n$ players and
$c_a\ge1$ is the number of tournaments with score vector $a$. These vectors
include the vertices of $\Pi_n$ and lie in $\Pi_n$: the Newton polytope of the
product is the Minkowski sum of the segments $[e_i,e_j]$, which is $\Pi_n$. So $\nabla f(u)$ is a convex
combination of the $a$ with positive weights and lies in the relative interior of $\Pi_n$.
The Hessian of $f$ is the covariance matrix of the $a$ under these weights; it
is positive definite on the hyperplane $\sum u_i=0$, because the $a$ span
$\Pi_n$ affinely. Hence $f$ is strictly convex on that hyperplane, and
$\nabla f$ is injective there and a local diffeomorphism. For $w$ in the relative
interior of $\Pi_n$, the function $f(u)-\langle w,u\rangle$ is at least
$\max_v\langle v-w,u\rangle$ over the vertices $v$ of $\Pi_n$, which grows linearly
on the hyperplane. So it has a minimum there, and at the minimum $\nabla f=w$.
\end{proof}

\subsection{Results}
Proposition~\ref{prop:real} says that the real, positive problem has one
solution. The subject of this note is the number of complex solutions.

How many complex solutions can the likelihood equations have for generic scores? Fix a connected
comparison graph and choose any positive totals on its edges. The answer depends only on the graph.
For a complete graph on $n$ items it is the ordered Bell number $a(n-1)$, beginning $1,3,13,75,541$.

To state this, let $\Gamma$ be a connected graph on $\{1,\dots,n\}$, let $m=(m_e)$ be positive real
numbers on its edges, and put
\[
W^{\Gamma,m}_i(\theta)=\sum_{k\sim i}m_{ik}\,\frac{\theta_i}{\theta_i+\theta_k},\qquad
Z_{\Gamma,m}=\sum_{ij\in\Gamma}m_{ij}\,[e_i,e_j]\subset\R^n ,
\]
the first sum over the neighbours of $i$, where $Z_{\Gamma,m}$ is the Minkowski sum of the segments
from $m_{ij}e_i$ to $m_{ij}e_j$, a zonotope in the hyperplane $\sum w_i=\sum_em_e$. For integers $m_e$
this is the expected number of wins when the pair $e$ is compared $m_e$ times, and
$W^{\Gamma,m}(\theta)=w$ are the score equations of that experiment. The functions $W^{\Gamma,m}_i$ are
rational and homogeneous of degree $0$. They are regular on the set
$U_\Gamma\subset\mathbb P^{n-1}(\C)$ where $\theta_i\ne0$ for all $i$ and $\theta_i+\theta_j\ne0$ for
the edges $ij$ of $\Gamma$, and they map it to the hyperplane $\sum_iw_i=\sum_em_e$. Put $\theta_n=1$
and let $\cD_\Gamma$ be the arrangement in $\R^{n-1}$ of the hyperplanes
\begin{equation}\label{eq:DGamma}
t_i=0\ \ (i<n),\qquad t_i+t_j=0\ \ (ij\in\Gamma,\ i<j<n),\qquad t_i+1=0\ \ (in\in\Gamma),
\end{equation}
and $\beta(\Gamma)$ the number of its bounded chambers.

\begin{theorem}\label{thm:sched}
Let $\Gamma$ be a connected graph and $m$ positive real numbers on its edges.
\begin{enumerate}
\item[(a)] The map $W^{\Gamma,m}$ is dominant and generically finite of degree
$\beta(\Gamma)$. For every real $w$ with $\sum_iw_i=\sum_em_e$ and $w_i<0$ for all $i<n$, the equations
$W^{\Gamma,m}(\theta)=w$ have exactly $\beta(\Gamma)$ solutions off the
hyperplanes $\theta_i=0$ and $\theta_i+\theta_j=0$ $(ij\in\Gamma)$; in the chart $\theta_n=1$ they are real, one in each bounded chamber
of $\cD_\Gamma$.
\item[(b)] On positive strengths modulo scaling, $W^{\Gamma,m}$ is a
real-analytic diffeomorphism onto the relative interior of $Z_{\Gamma,m}$.
\end{enumerate}
\end{theorem}

So the degree of the estimate, as an algebraic function of the numbers of wins,
is determined by the graph of the pairs that are compared. The numbers of
comparisons change the polytope of attainable expected scores, and not the degree.
The theorem is about generic score vectors at a fixed $m$. For integers $m_e$ only finitely many
score vectors can be observed, and the theorem does not say that each of them has $\beta(\Gamma)$
preimages. The score vectors of (a) with $w_i<0$ for all $i<n$ lie outside $Z_{\Gamma,m}$, whose
points have nonnegative coordinates: they are not attainable expected scores, but at them the count is
exact and every solution is real.

\emph{The round robin.} For the complete graph with every $m_{ij}=1$, the unit round robin,
$W^{\Gamma,m}$ is the map $W$ of \eqref{eq:W}, the zonotope is $\Pi_n$, and (b) is
Proposition~\ref{prop:real}. The functions $W_i$ are regular on
\[
U_n=\bigl\{\theta\in\mathbb P^{n-1}(\C):\ \theta_i\ne0\ \text{for all } i,\ \ \theta_i+\theta_j\ne0\ \text{for all } i<j\bigr\},
\]
and map it to the hyperplane $H_n=\{w\in\C^n:\sum w_i=\binom n2\}$. Let
\[
a(m)=\sum_{k=0}^{m}k!\,S(m,k)
\]
be the ordered Bell (Fubini) number \cite{OEIS}, the number of ordered set partitions of an
$m$-element set; here $S(m,k)$ is the Stirling number of the second kind. Its
first values are $a(0),\dots,a(5)=1,1,3,13,75,541$. The complete graph has $\beta(K_n)=a(n-1)$
(Lemma~\ref{lem:bell}), and Theorem~\ref{thm:sched} becomes the following.

\begin{theorem}\label{thm:degree}
The score map $W:U_n\to H_n$ is dominant and generically finite of degree
$a(n-1)$: there is a nonempty Zariski open subset $V\subset H_n$ such that
every $w\in V$ has exactly $a(n-1)$ preimages in $U_n$, and the differential
of $W$ is invertible at each of them.
\end{theorem}

\begin{corollary}\label{cor:rational}
The maximum likelihood estimate in a unit round robin is an algebraic function of
the score vector of degree $a(n-1)$. For $n\ge3$ the inverse of the score map
is not a rational function.
\end{corollary}

\begin{proof}
A rational inverse on the positive reals would give a rational map
$H_n\dashrightarrow U_n$ inverse to $W$ on a Zariski dense set, so $W$ would be
birational and of degree $1$; but $a(n-1)\ge3$ for $n\ge3$.
\end{proof}

\begin{corollary}\label{cor:allreal}
Let $w\in H_n$ be real with $w_i<0$ for all $i<n$, or with $w_i>n-1$ for all
$i<n$. Then the score equations \eqref{eq:score} have exactly $a(n-1)$ solutions in
$U_n$. All of them are real, and the differential of $W$ is invertible at each.
\end{corollary}

In the second case the solutions are the coordinatewise inverses of those of
the first, and they lie in unbounded chambers. By Proposition~\ref{prop:real}, a real $w$ in the interior of $\Pi_n$ has
exactly one positive preimage. It can have fewer real preimages than
complex ones, and so can a real $w$ outside $\Pi_n$ that is in neither case of
the corollary: Example~\ref{ex:three} shows all three situations for $n=3$.

\begin{example}[$n=3$]\label{ex:three}
With $\theta_3=1$ and $t=(\theta_1,\theta_2)$ the arrangement consists of the five lines
$t_1=0$, $t_2=0$, $t_1+t_2=0$, $t_1=-1$, $t_2=-1$, and it has three bounded chambers
(Figure~\ref{fig:three}). For $w=(-1,-1,5)$, outside the permutohedron, the score equations are the
critical equations of $t_1t_2(t_1+t_2)(t_1+1)(t_2+1)$. Eliminating $t_2$ leaves
$(5t_1+3)(3t_1^2+t_1-1)=0$, and the three solutions
\[
\bigl(-\tfrac35,-\tfrac35\bigr),\qquad \bigl(\tfrac{-1-\sqrt{13}}6,\tfrac{-1+\sqrt{13}}6\bigr),\qquad \bigl(\tfrac{-1+\sqrt{13}}6,\tfrac{-1-\sqrt{13}}6\bigr)
\]
are real, one in each bounded chamber. In the bijection of Corollary~\ref{cor:bij}
the square is the chamber of the ordered partition $(\{1,2\})$ of $\{1,2\}$, and
the two triangles are those of $(\{1\},\{2\})$ and $(\{2\},\{1\})$. At the centre $w=(1,1,1)$ of the
permutohedron the three solutions are $\theta=(1,1,1)$, $(\omega,\bar\omega,1)$
and $(\bar\omega,\omega,1)$ with $\omega=e^{2\pi i/3}$: one is positive and
the other two are not real. The target $w=(-1,1,3)$ lies outside the
permutohedron and in neither case of Corollary~\ref{cor:allreal}; there $t_1$ is a root
of $9t_1^3+8t_1^2-1$, which has one real root, so one
solution is real and two are not.

On the line $w=(a,a,3-2a)$ everything is explicit. Since
\[
W_1-W_2=\frac{(t_1-t_2)(t_1t_2+2t_1+2t_2+1)}{(t_1+t_2)(t_1+1)(t_2+1)},
\]
one solution is $t_1=t_2=(2a-1)/(3-2a)$, and the other two have
$t_1+t_2=1/(a-2)$ and $t_1t_2=a/(2-a)$, so that
\[
(t_1-t_2)^2=\frac{4(a-1)^2-3}{(a-2)^2}.
\]
For $a\notin\{0,\tfrac12,\tfrac32,2\}$ these are points of $U_3$, and they are distinct unless
$a=1\pm\tfrac{\sqrt3}2$, where all three coincide. All three are real when $a<1-\tfrac{\sqrt3}2$ or
$a>1+\tfrac{\sqrt3}2$, and only the first is real in between. The line meets the
interior of the permutohedron for $\tfrac12<a<\tfrac32$; so for
$1-\tfrac{\sqrt3}2<a<\tfrac12$ the score vector is outside the permutohedron and has one real solution.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.9]
\fill[gray!18] (-1,-1) rectangle (0,0);
\fill[gray!18] (0,0)--(-1,0)--(-1,1)--cycle;
\fill[gray!18] (0,0)--(0,-1)--(1,-1)--cycle;
\draw (-1.5,0)--(1.5,0) node[right] {\small $t_2=0$};
\draw (0,-1.5)--(0,1.5) node[above] {\small $t_1=0$};
\draw (-1,-1.5)--(-1,1.5) node[above] {\small $t_1=-1$};
\draw (-1.5,-1)--(1.5,-1) node[right] {\small $t_2=-1$};
\draw (-1.4,1.4)--(1.4,-1.4) node[below right] {\small $t_1+t_2=0$};
\fill (-0.6,-0.6) circle (0.035);
\fill (-0.7676,0.4343) circle (0.035);
\fill (0.4343,-0.7676) circle (0.035);
\end{tikzpicture}
\caption{The arrangement for $n=3$ with $\theta_3=1$. The three bounded chambers
are shaded; the dots are the three solutions of the score equations for
$w=(-1,-1,5)$.}\label{fig:three}
\end{figure}

\emph{Graphs.} The number $\beta(\Gamma)$ can be read off the graph, and this gives the examples and
decides when the estimate is a rational function of the scores. Write $W^\Gamma=W^{\Gamma,1}$ for one
comparison per edge, so that $W^\Gamma_i(\theta)=\sum_{k\sim i}\theta_i/(\theta_i+\theta_k)$. The
first sentence of the next theorem is the case $m=1$ of Theorem~\ref{thm:sched}(a), and its
likelihood statement is the graph version of Theorem~\ref{thm:ml} below.

\begin{theorem}\label{thm:graph}
For a connected graph $\Gamma$, the score map $W^\Gamma$ on $U_\Gamma$ is dominant and
generically finite of degree $\beta(\Gamma)$, the number of bounded chambers
of $\cD_\Gamma$. The same number is the maximum likelihood degree of the
Bradley--Terry model with comparison graph $\Gamma$, for generic data. Moreover
\[
\beta(\Gamma)=\sum_{\epsilon}\alpha_n(\Gamma_\epsilon)=\bigl|Z_{-\Gamma}'(0)\bigr| .
\]
Here $\epsilon$ runs over the sign patterns in $\{\pm1\}^n$ with $\epsilon_n=1$,
$\Gamma_\epsilon$ is the spanning subgraph of the edges $ij$ with
$\epsilon_i\ne\epsilon_j$, $\alpha_n(G)$ is the number of acyclic orientations of $G$
whose only sink is the vertex $n$, and $Z_{-\Gamma}'(0)$ is the derivative at $0$ of the zero-free chromatic polynomial of the signed graph
with all edges of $\Gamma$ negative; the absolute value is $(-1)^{n-1}Z_{-\Gamma}'(0)$. In particular $\beta=1$ for a tree,
$\beta=n-1$ for a cycle of even length $n$, $\beta=n$ for a cycle of odd
length $n$, and $\beta(K_n)=a(n-1)$. If $\Gamma$ is bipartite, $\beta(\Gamma)=|P_\Gamma'(0)|$ with
$P_\Gamma$ the chromatic polynomial. In general $\beta(\Gamma)$ is the product of $\beta(B)$ over the
blocks $B$ of $\Gamma$, and $\beta(\Gamma)\ge3$ unless $\Gamma$ is a tree. So the inverse of
$W^\Gamma$ is a rational function if and only if $\Gamma$ is a tree.
\end{theorem}

For a tree the inverse is explicit. A leaf $i$ with neighbour $k$ has
$w_i=\theta_i/(\theta_i+\theta_k)$, so $\theta_i/\theta_k=w_i/(1-w_i)$; removing the leaf
and replacing $w_k$ by $w_k-(1-w_i)$ gives the score equations of the smaller tree.

\emph{Generic data.} The likelihood count drops the restriction to one comparison per pair. Suppose
$i$ beat $j$ in $u_{ij}$ of their $m_{ij}=u_{ij}+u_{ji}$ comparisons. The
likelihood is
\begin{equation}\label{eq:lik}
L_u(\theta)=\prod_{i\ne j}\Bigl(\frac{\theta_i}{\theta_i+\theta_j}\Bigr)^{u_{ij}}
=\prod_i\theta_i^{w_i}\prod_{i<j}(\theta_i+\theta_j)^{-m_{ij}},\qquad w_i=\sum_ju_{ij}.
\end{equation}

\begin{theorem}\label{thm:ml}
For all integer data $(u_{ij})_{i\ne j}$ outside a proper algebraic hypersurface,
the likelihood $L_u$ has exactly $a(n-1)$ critical points on $U_n$, all
nondegenerate. That is, the maximum likelihood degree of the Bradley--Terry
model on $n$ items, in its parametrization by $\theta$, is $a(n-1)$.
\end{theorem}

Here the model is the set of vectors of win probabilities $p_{ij}=\theta_i/(\theta_i+\theta_j)$,
$i<j$, and the numbers of comparisons $m_{ij}$ are fixed by the design; over the complex numbers
we mean its Zariski closure. The parametrization
loses nothing. The odds $p_{ij}/(1-p_{ij})=\theta_i/\theta_j$ determine $\theta$ up to a common
factor, so $\theta\mapsto(p_{ij})$ is an isomorphism of $U_n$ onto the set of points of this closure at
which no $p_{ij}$ is $0$ or $1$, and the critical points of the likelihood on the two sides
correspond.

Theorem~\ref{thm:ml} is a direct application of Huh's theorem \cite{Huh} on the
likelihood degree of a very affine variety, since for generic data the
exponents in \eqref{eq:lik} are generic. At fixed numbers of comparisons they lie on an affine slice
of the homogeneous weight space, and Section~\ref{sec:intro-argument} gives the step that Theorems~\ref{thm:sched} and~\ref{thm:degree}
need.

\emph{The series.} This paper is one of four on the score map of the Bradley--Terry model, read in
this order: the number of its complex solutions (this paper), the canonical forms of the bounded
chambers that count them \cite{CF}, the score map at the boundary of its fibres \cite{B}, and its real
solutions inside the score polytope \cite{R}. In all four the \emph{round robin} is the
complete comparison graph with positive numbers of comparisons $m_{ij}$, and the \emph{unit round robin}
has every $m_{ij}=1$. Here Theorem~\ref{thm:sched} holds for arbitrary positive numbers of comparisons
on the edges, and Section~\ref{sec:arr} does not involve them. The other statements fix one comparison
per pair, except Theorem~\ref{thm:ml} and the likelihood statement of Theorem~\ref{thm:graph}, which
are about generic data, in which the numbers of comparisons vary too.

\subsection{Related work}
That the number of critical points of a product of powers of real linear
forms is the number of bounded chambers of the arrangement is Varchenko's
theorem \cite[Theorem~(1.2.1)]{Var}: for a real arrangement with a vertex and positive real
exponents there is exactly one critical point in each bounded chamber, and all critical points
are real and nondegenerate. Orlik and Terao \cite{OT} treated
complex arrangements with generic exponents and Huh \cite{Huh} smooth very affine varieties. Catanese,
Ho\c{s}ten, Khetan and Sturmfels \cite[Theorem~14]{CHKS} state the real linear case
in the language of likelihood degrees, for positive integer data: the
likelihood degree is the number of bounded regions, and all critical points
are real; see also \cite{HS}. Lemma~\ref{lem:real} is Varchenko's theorem for the arrangement
at hand, and we include a short proof. Theorem~\ref{thm:degree} is thus
a corollary of a known theorem and a count of chambers, and the count is in the
literature on signed graphs, as described below. Sturmfels and Welker
\cite{SW} study ranking models as algebraic varieties; they show that the
Bradley--Terry model is toric, cut out by the circuits of the comparison graph,
and compute degrees of the Plackett--Luce varieties. Kahle, K\"uhne, M\"uhlherr, Sturmfels and
Wiesmann \cite{KKMSW} compute the likelihood correspondence of an arrangement from its module of
logarithmic derivations, with graphic arrangements among the examples. For a bipartite comparison
graph the generic-data formula of Theorem~\ref{thm:graph} also follows from the Lawrence-lift
calculation of Brysiewicz and Maraj \cite[Corollary~33]{BM}, which gives $T_\Gamma(1,0)$, the Tutte
polynomial at $(1,0)$; for a connected graph this is $|P_\Gamma'(0)|$. To see the identification,
orient the edges, let $B$ be the incidence matrix of the orientation, and put $x_e=m_ep_e$ and
$y_e=m_e(1-p_e)$, the expected wins and losses of the tail of $e$. The linear equations of the Lawrence
lift fix $x+y=m$ and $Bx=Bu$ for the observed oriented counts $u$, which is the score constraint up to
a fixed shift, and its torus equations say that $x_e/y_e=\theta_i/\theta_j$ along each oriented edge
$e=(i,j)$. We give a formula for every connected comparison graph, and establish the generic score
count for every fixed choice of positive edge totals (Theorem~\ref{thm:sched}). For graphs that are not
bipartite, the complete graph on three or more items among them, we did not find the likelihood degree
of the Bradley--Terry model in the literature.

The count belongs to a family that has been studied in general. The likelihood \eqref{eq:lik}
is a product of powers of the coordinates and of the binomials $\theta_i+\theta_j$. Give each
binomial coefficients, $a_e\theta_i+b_e\theta_j$ for the edge $e=ij$. These are the likelihood
functions of several polynomials of Goertz, Sturmfels and Telen \cite[Section~7]{GST}, with
the coefficients in the role of the scaling parameters of a scaled toric model
\cite{HS,ABB}, and the Bradley--Terry model is the scaling $a_e=b_e=1$. For one polynomial,
the likelihood degree is the degree of the toric variety for generic scalings
\cite[Theorem~3.2]{HS}, and Am\'endola et al.\ \cite{ABB} show that it is smaller exactly on the
zero set of the principal
$A$-determinant of the configuration. For several polynomials, \cite[Theorem~7.5]{GST} is a
statement of this kind, under hypotheses on the configuration and on the exponents that we do not
check for general graphs: the largest number of critical points is the normalized volume of the
Cayley polytope. For
arrangements of hyperplanes, Fevola and Matsubara-Heo \cite{FM} study the set of coefficients
at which the signed Euler characteristic of the complement drops. The
Bradley--Terry coefficients can lie in this set, and for some graphs they do not. For the cycle $C_n$ the Cayley
configuration is a circuit of $2n$ points, the generic count is $n$, and the count is
$n-1$ exactly when $\prod_ea_e=(-1)^n\prod_eb_e$ (Remark~\ref{rem:scaling}), which is where the
principal $A$-determinant of the circuit vanishes; with all
coefficients $1$ this holds for even $n$ and fails for odd $n$. For a tree the count is $1$
for all nonzero coefficients. So
Theorem~\ref{thm:graph} is a count at one scaling, which is special for some graphs and not for
others, and the answer is read off a signed
graph and not off a volume. The two kinds of parameters behave differently: the numbers of
comparisons are exponents and leave the arrangement as it is (Theorem~\ref{thm:sched}), while the
coefficients move its hyperplanes and can change the count.

The arrangement of the hyperplanes $x_i=0$ and $x_i+x_j=0$ $(ij\in\Gamma)$ is the arrangement
of the signed graph with all edges of $\Gamma$ negative and a half edge at every vertex, and the
counts of Section~\ref{sec:arr} are in Zaslavsky's work on the colourings of signed graphs. The
characteristic polynomial is the zero-free (balanced) chromatic polynomial $Z_{-\Gamma}$ of the all-negative
graph, shifted by one \cite[(1.3)]{ZasCI}; see \cite{ZasSG} for the two chromatic
polynomials of a signed graph and \cite{HKK}
for the convention with all coordinate hyperplanes. Zaslavsky expands $Z_{-\Gamma}$ over the flats
of $\Gamma$ \cite[Theorem~5.2]{ZasCI}, and the first formula of Lemma~\ref{lem:chi} is a
regrouping of that expansion. For the complete graph his expansion \cite[(5.7)]{ZasCI} is
\eqref{eq:chiK} after the shift, and he finds that the linear coefficient of $Z_{-K_n}$ is
$\sum_jj!\,S(n-1,j)$ in absolute value \cite[(5.10)]{ZasCI}. That is the number $a(n-1)$ of Lemma~\ref{lem:bell}, and by
the count of bounded chambers recalled in Section~\ref{sec:arr} it is the number of bounded
chambers of $\cD_n$; his paper states the coefficient and not the chambers. His counting by signs \cite[Theorem~2.2]{ZasCI}, with the theorem of Greene and
Zaslavsky on orientations with one source \cite[Theorem~7.3]{GZ}, gives the sum over sign
patterns in Theorem~\ref{thm:graph} as a number. The chambers of the arrangement of a signed graph correspond to the acyclic
orientations of the signed graph, in the sense of Zaslavsky \cite{ZasSG,ZasOr};
Proposition~\ref{prop:orient} is the form this takes here, with the bounded
chambers of the slice singled out. So on the combinatorial side this note adds the list of the
bounded chambers (Proposition~\ref{prop:orient}, Corollary~\ref{cor:bij}), and its contribution
is the identification with the Bradley--Terry model: these numbers are the degree of the score
map, for every fixed positive choice of the numbers of comparisons, and the likelihood degree, which
for bipartite graphs also follows from \cite[Corollary~33]{BM}.

What is counted here is
the number of bounded chambers after one coordinate is set to $1$. Ren
\cite{Ren} counts the bounded chambers of the same central arrangement cut by a
\emph{generic} affine hyperplane; those numbers are $1,2,7,35,226$ for $n=1,\dots,5$, and they
differ from ours for $n\ge2$ because the slice $x_n=1$ is not generic. Ren's question has a
statistical side as
well: he studies the product $\prod_i|x_i|^{u_i}\prod_{i<j}|x_i+x_j|^{u_{ij}}$ on the hyperplane
$\sum_ix_i=1$ in connection with maximum likelihood for a latent allocation model, and the count
for a generic slice bounds the number of its critical points \cite[Remark~9]{Ren}. Ren also maps the
chambers of the central arrangement two to one onto the ordered set partitions of
$\{1,\dots,n\}$ \cite[Lemma~15]{Ren}, with the blocks in the order of decreasing absolute value,
the reverse of ours. Taking from each pair of opposite chambers the one with $x_n>0$ gives the
first statement of
Corollary~\ref{cor:bij}; the description of the bounded chambers of our slice is
the second.

The bounded chambers also carry differential forms. Eur and Lam
\cite[Proposition~5.1, Theorem~5.2]{EL} record that the number of bounded
chambers of a real arrangement, with one hyperplane at infinity, is the beta
invariant, and show that the canonical forms of the bounded chambers, in the sense
of positive geometry, are a basis of the top cohomology of the Aomoto complex
for generic exponents. For $\cD_n$, Corollary~\ref{cor:bij} lists these chambers and
Remark~\ref{rem:order} describes them as order polytopes.

\subsection{The chamber argument}\label{sec:intro-argument}
The degree of the score map is found at real points where all exponents are positive. At fixed
numbers of comparisons $m$, the score equations $W^{\Gamma,m}(\theta)=w$ are the critical equations of
the master function $\prod_{i<n}\theta_i^{-w_i}\prod_{ij\in\Gamma}(\theta_i+\theta_j)^{m_{ij}}$ in the
chart $\theta_n=1$ (Section~\ref{sec:proof}). At a real score vector with $w_i<0$ for all $i<n$ this is
a product of positive powers of real linear forms, so by Varchenko's theorem all its critical points are
real and there is exactly one in each bounded chamber of $\cD_\Gamma$ (Lemma~\ref{lem:real}); no
theorem on generic exponents is needed. These score vectors lie outside the zonotope of attainable
scores, but they form a Zariski dense set, so they detect the degree. The count is exact and
elementary there, and it holds for every fixed choice of the numbers of comparisons. For generic data
the exponents $w_i$ and $-m_{ij}$ have both signs, and the count rests on Huh's theorem
(Lemma~\ref{lem:huh}). All these counts are $\beta(\Gamma)$.

Section~\ref{sec:arr} counts the bounded chambers: by sign patterns and acyclic orientations
(Proposition~\ref{prop:orient}), through the characteristic polynomial (Lemmas~\ref{lem:chi}
and~\ref{lem:signed}), and, for the complete graph, by the ordered set partitions of
$\{1,\dots,n-1\}$ (Corollary~\ref{cor:bij}), each bounded chamber being an order polytope
(Remark~\ref{rem:order}). Section~\ref{sec:proof} runs the argument with arbitrary positive numbers of
comparisons and specializes it to the round robin and to one comparison per edge.

\section{Arrangements and their bounded chambers}\label{sec:arr}

For a graph $\Gamma$ on $\{1,\dots,n\}$ let $\cA_\Gamma$ be the central
arrangement in $\C^n$ of the hyperplanes $x_i=0$ for all $i$ and $x_i+x_j=0$
for the edges $ij$ of $\Gamma$. Its restriction to $x_n=1$ is the arrangement
$\cD_\Gamma$ of \eqref{eq:DGamma} in $\C^{n-1}$. Both are defined over $\Z$, and
$\cD_\Gamma$ is essential, since it contains the $n-1$ coordinate hyperplanes. We write $\cA_n$ and $\cD_n$
for the complete graph. The complement of $\cD_n$ in $\C^{n-1}$ is the set
$U_n$ of the introduction, in the chart $\theta_n=1$.

We use three standard facts about the characteristic polynomial $\chi$ of an
arrangement \cite{OTbook,Stanley}.
\begin{itemize}
\item \emph{Finite fields} \cite{Ath}, \cite[Theorem~5.15]{Stanley}. If an arrangement in a
$d$-dimensional space is defined over $\Z$, then for all large primes $p$ the
number of points of $\F_p^d$ on none of its hyperplanes is $\chi(p)$.
\item \emph{Bounded chambers} \cite{Zas}, \cite[Theorem~2.5]{Stanley}. A real
essential arrangement in $\R^d$ has $(-1)^d\chi(1)$ bounded chambers.
\item \emph{Euler characteristic} \cite{OTbook}; see also \cite{Huh}. The complement of a complex
arrangement has Euler characteristic $\chi(1)$.
\end{itemize}

The formulas of the next two lemmas come from Zaslavsky's paper \cite{ZasCI}, where they are
stated for signed graphs: the first formula of Lemma~\ref{lem:chi} is a regrouping of
\cite[(5.5)]{ZasCI} after the shift \cite[(1.3)]{ZasCI}, formula \eqref{eq:chiK} is
\cite[(5.7)]{ZasCI} after the same shift, and the number in
Lemma~\ref{lem:bell} is \cite[(5.10)]{ZasCI}. The statements about the slice $x_n=1$ are deduced
from them here. We include short proofs by counting points.

\begin{lemma}\label{lem:chi}
For every graph $\Gamma$ on $\{1,\dots,n\}$,
\[
\chi_{\cA_\Gamma}(q)=\sum_{\pi}2^{\,c(\pi)}\prod_{\ell=0}^{|\pi|-1}\Bigl(\frac{q-1}2-\ell\Bigr),\qquad
\chi_{\cD_\Gamma}(q)=\frac{\chi_{\cA_\Gamma}(q)}{q-1},
\]
where $\pi$ runs over the set partitions of $\{1,\dots,n\}$, $|\pi|$ is the number of
blocks, and $c(\pi)$ is the total number of connected components of the subgraphs
of $\Gamma$ induced on the blocks. For the complete graph,
\begin{equation}\label{eq:chiK}
\chi_{\cA_n}(q)=\sum_{k=1}^nS(n,k)\prod_{\ell=1}^{k}\bigl(q-(2\ell-1)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $p$ be a large prime. A point $x\in\F_p^n$ off the coordinate hyperplanes
is $x_i=\epsilon_iv_i$ with $\epsilon_i=\pm1$ and $v_i$ in a fixed set of
representatives of the $(p-1)/2$ classes of $\F_p^*/\{\pm1\}$. Then $x_i+x_j=0$
exactly when $v_i=v_j$ and $\epsilon_i\ne\epsilon_j$. Group the indices by the
value of $v$: this is a set partition $\pi$, its blocks carry distinct
classes, which can be chosen in $\prod_{\ell<|\pi|}((p-1)/2-\ell)$ ways, and
$x$ avoids the hyperplanes $x_i+x_j=0$ of the edges exactly when $\epsilon$ is
constant on each connected component of each induced subgraph. This gives
the first formula at $q=p$, hence as polynomials. For the complete graph every
block is connected, $c(\pi)=|\pi|$, and $2^k\prod_{\ell<k}((q-1)/2-\ell)=\prod_{\ell=1}^k(q-(2\ell-1))$.
Finally, scaling by $\F_p^*$ acts freely on the points off $\cA_\Gamma$, and each
orbit meets $x_n=1$ once, so the count for $\cD_\Gamma$ is the count for
$\cA_\Gamma$ divided by $p-1$.
\end{proof}

\begin{lemma}\label{lem:bell}
$\chi_{\cD_n}(1)=(-1)^{n-1}a(n-1)$. So $\cD_n$ has $a(n-1)$ bounded chambers,
and its complex complement has Euler characteristic $(-1)^{n-1}a(n-1)$.
\end{lemma}

\begin{proof}
By \eqref{eq:chiK}, $\chi_{\cD_n}(1)=\sum_kS(n,k)\prod_{\ell=2}^k(2-2\ell)=\sum_kS(n,k)(-2)^{k-1}(k-1)!$.
Since $\sum_nS(n,k)z^n/n!=(e^z-1)^k/k!$,
\[
\sum_{n\ge1}\chi_{\cD_n}(1)\frac{z^n}{n!}=-\frac12\sum_{k\ge1}\frac{\bigl(-2(e^z-1)\bigr)^k}{k}=\frac12\log\bigl(2e^z-1\bigr),
\]
whose derivative is $e^z/(2e^z-1)=1/(2-e^{-z})$. As $1/(2-e^{z})=\sum_ma(m)z^m/m!$, the
derivative is $\sum_m(-1)^ma(m)z^m/m!$, and comparing coefficients gives the claim. The
rest is the second and third facts above, with $d=n-1$.
\end{proof}

Corollary~\ref{cor:bij} below counts the bounded chambers of $\cD_n$ a second time, by a
bijection, without the characteristic polynomial.

\begin{lemma}\label{lem:signed}
Let $\Gamma$ be a graph on $\{1,\dots,n\}$ and $\beta(\Gamma)=(-1)^{n-1}\chi_{\cD_\Gamma}(1)$
the number of bounded chambers of $\cD_\Gamma$. Then
$\beta(\Gamma)=|\chi_{\cA_\Gamma}'(1)|=|Z_{-\Gamma}'(0)|$. For a tree $\beta=1$;
for the cycle $C_n$, $\beta=n-1$ if $n$ is even and $\beta=n$ if $n$ is odd; and
$\beta(\Gamma)=|P_\Gamma'(0)|$ if $\Gamma$ is bipartite. If $\Gamma$ is connected with blocks
$B_1,\dots,B_b$, then $\beta(\Gamma)=\prod_i\beta(B_i)$. For every edge $e$ of a graph $\Gamma$,
$\beta(\Gamma-e)\le\beta(\Gamma)$; and $\beta(\Gamma)\ge3$ if $\Gamma$ is connected and not a tree.
\end{lemma}

\begin{proof}
The first equality is $\chi_{\cA_\Gamma}(q)=(q-1)\chi_{\cD_\Gamma}(q)$. The second is
$\chi_{\cA_\Gamma}(q)=Z_{-\Gamma}(q-1)$ \cite[(1.3)]{ZasCI}, \cite[(1.1)]{HKK}; it can also be
read off Lemma~\ref{lem:chi}, since for even $q-1=2m$ the sum counts the colourings of
the vertices by $\{\pm1,\dots,\pm m\}$ in which adjacent vertices never get opposite
colours. If $\Gamma$ is bipartite, changing the sign of $x_i$ on one side turns
$x_i+x_j=0$ into $x_i-x_j=0$, so $\chi_{\cA_\Gamma}(q)=P_\Gamma(q-1)$. For a tree
$P_\Gamma(q)=q(q-1)^{n-1}$ and $|P_\Gamma'(0)|=1$. For an even cycle
$P_\Gamma(q)=(q-1)^n+(q-1)$ and $|P_\Gamma'(0)|=n-1$. For an odd cycle
$Z_{-\Gamma}(q)=(q-1)^n+1$ \cite[Example~4.1]{HKK} and $|Z_{-\Gamma}'(0)|=n$. Finally, if two
signed graphs meet in a single vertex, the zero-free polynomial of their union is the product of
theirs divided by $q$ \cite[Lemma~2.1]{HKK}; so $Z_{-\Gamma}(q)=q^{1-b}\prod_iZ_{-B_i}(q)$, and since
every factor vanishes at $q=0$, the derivative at $0$ is the product of the derivatives.

For the inequality, let $H$ be the hyperplane of the edge $e$. The arrangements $\cD_\Gamma$ and
$\cD_{\Gamma-e}=\cD_\Gamma\setminus\{H\}$ both have rank $n-1$, so the number of bounded chambers of
$\cD_\Gamma$ is that of $\cD_{\Gamma-e}$ plus that of the restriction of $\cD_\Gamma$ to $H$
\cite[Lemma~2.1]{Stanley}. Finally, a connected graph that is not a tree has a connected spanning
subgraph with exactly one cycle. The blocks of that subgraph are the cycle and single edges, so
its $\beta$ is that of the cycle, which is at least $3$; and $\Gamma$ is obtained from it by
adding edges.
\end{proof}

By a theorem of Greene and Zaslavsky \cite[Theorem~7.3]{GZ}, for a connected graph $\Gamma$ the
number $|P_\Gamma'(0)|$ is the number
of acyclic orientations of $\Gamma$ with a single source at a prescribed vertex.
The number $\beta(\Gamma)=|\chi_{\cA_\Gamma}'(1)|$ is the beta invariant of Crapo
\cite{Crapo} of the matroid of the linear forms $x_i$ and $x_i+x_j$ $(ij\in\Gamma)$.
It does not depend on which item is given strength $1$: the scaling argument in the proof of
Lemma~\ref{lem:chi} applies to the slice $x_k=1$ for every $k$.

\begin{remark}[other coefficients]\label{rem:scaling}
Let $\Gamma$ be connected, and replace each form $x_i+x_j$ by $a_ex_i+b_ex_j$, with nonzero complex
numbers $a_e,b_e$ for the
edge $e=ij$. The slice $x_n=1$ of the new arrangement is again essential. The proofs of
Lemma~\ref{lem:huh} and of the likelihood statement of Theorem~\ref{thm:graph} in
Section~\ref{sec:proof} use only this and the connectedness of $\Gamma$, through which every
vector of exponents comes from data: for generic data the function
$\prod_i\theta_i^{w_i}\prod_e(a_e\theta_i+b_e\theta_j)^{-m_e}$ has $|\chi(1)|$ critical points,
with $\chi$ the characteristic polynomial of the slice. For a tree this is $1$ as before, since
rescaling the coordinates brings all coefficients to $1$. For the cycle with edges
$\{k,k+1\}$, indices modulo $n$, and forms $a_kx_k+b_kx_{k+1}$, put
$\rho=\prod_{k=1}^n(-a_k/b_k)$. Then
\[
|\chi(1)|=\begin{cases}n-1&\text{if }\rho=1,\\ n&\text{if }\rho\ne1.\end{cases}
\]
Indeed, the substitution $x_k=u_k\prod_{l<k}(-a_l/b_l)$ turns the forms of the edges into nonzero
multiples of $u_k-u_{k+1}$ for $k<n$ and of $u_1-\rho u_n$. Every maximal minor of the matrix of
the $2n$ forms $u_k$, $u_k-u_{k+1}$ and $u_1-\rho u_n$ is $0$, $\pm1$, $\pm\rho$ or
$\pm(1-\rho)$: the minor of the $n$ forms of the edges is $\pm(1-\rho)$, and a minor that uses a
coordinate form reduces to a minor of the incidence matrix of a union of paths, in which one entry
may be $-\rho$ in place of $-1$. So the matroid of the forms depends only on whether $\rho=1$, and we may take
$\rho=1$ or $\rho=2$. Let $p$ be a large prime. As in the proof of Lemma~\ref{lem:chi}, the points of the slice off the arrangement are counted by the sequences
$(u_1,\dots,u_n)$ in $\F_p^*$ with $u_n=1$, $u_k\ne u_{k+1}$ for $k<n$ and $u_1\ne\rho$. If
$\rho=1$ these are the proper colourings of the cycle by $p-1$ colours with the colour of one
vertex fixed, and $\chi(q)=\bigl((q-2)^n+(-1)^n(q-2)\bigr)/(q-1)$. If $\rho\ne1$, there are
$(p-2)^{n-1}$ sequences satisfying all conditions but the last, and those with $u_1=\rho$ are the walks of length $n-1$ between two
given distinct vertices of the complete graph on $p-1$ vertices, of which there are
$\bigl((p-2)^{n-1}-(-1)^{n-1}\bigr)/(p-1)$; so
$\chi(q)=\bigl((q-2)^n-(-1)^n\bigr)/(q-1)$. The values at $q=1$ are $(-1)^{n-1}(n-1)$ and
$(-1)^{n-1}n$. With all coefficients $1$ we have $\rho=(-1)^n$, which gives the two cases of
Lemma~\ref{lem:signed}. The condition $\rho=1$ reads $\prod_ka_k=(-1)^n\prod_kb_k$.
\end{remark}

\subsection{Chambers and orientations}
The bounded chambers can be listed. Put $t_n=1$. A point of $\R^{n-1}$ off the
coordinate hyperplanes is $t_i=\epsilon_ir_i$ with $\epsilon_i=\pm1$ and $r_i>0$,
where $\epsilon_n=1$ and $r_n=1$. For a sign pattern $\epsilon$ let
$\Gamma_\epsilon$ be the spanning subgraph of $\Gamma$ with the edges $ij$ such that
$\epsilon_i\ne\epsilon_j$.

\begin{proposition}\label{prop:orient}
Let $\Gamma$ be a graph on $\{1,\dots,n\}$. The chambers of $\cD_\Gamma$ are in
bijection with the pairs $(\epsilon,o)$ of a sign pattern $\epsilon$ with
$\epsilon_n=1$ and an acyclic orientation $o$ of $\Gamma_\epsilon$: the chamber
consists of the points with signs $\epsilon$ and $r_i<r_j$ for every edge
$i\to j$ of $o$. The chamber is bounded if and only if $n$ is the only sink of
$o$. Hence $\beta(\Gamma)=\sum_\epsilon\alpha_n(\Gamma_\epsilon)$.
\end{proposition}

\begin{proof}
If $\epsilon_i=\epsilon_j$ then $t_i+t_j\ne0$. If $\epsilon_i\ne\epsilon_j$ then
$t_i+t_j=0$ exactly when $r_i=r_j$; this includes $t_i+1=0$, which is
$r_i=r_n$. So the chambers with sign pattern $\epsilon$ are the connected
components of the set $R_\epsilon$ of $r\in\R^n_{>0}$ with $r_n=1$ and $r_i\ne r_j$ for the
edges $ij$ of $\Gamma_\epsilon$. A point of $R_\epsilon$ orients each edge from the
smaller coordinate to the larger, and this orientation is acyclic. For an
acyclic orientation $o$, the points of $R_\epsilon$ that induce $o$ form a convex
set, which is not empty because $o$ extends to a linear order of the
vertices. So these sets are the connected components of $R_\epsilon$; this is
the usual correspondence between the regions of a graphic arrangement and
the acyclic orientations of the graph \cite{GZ}.

Let $C$ be the chamber of $(\epsilon,o)$. If $n$ is the only sink, a directed
path leads from every vertex $i$ to a sink, hence to $n$, and $r_i<r_n=1$ on
$C$; so $C$ is bounded. If $j\ne n$ is a sink, every condition on $r_j$ is of
the form $r_i<r_j$, so $r_j$ can be increased without bound inside $C$. A
vertex without edges in $\Gamma_\epsilon$ is a sink.
\end{proof}

As a number, the last formula also follows from Zaslavsky's counting by signs
\cite[Theorem~2.2]{ZasCI}. A zero-free colouring by $\{\pm1,\dots,\pm\mu\}$ is a sign pattern
together with a colouring of the vertices by the magnitudes $1,\dots,\mu$ that is proper on
$\Gamma_\epsilon$, so $Z_{-\Gamma}(2\mu)=\sum_\epsilon P_{\Gamma_\epsilon}(\mu)$ over all $2^n$
sign patterns. The patterns $\epsilon$ and $-\epsilon$ give the same graph, so $Z_{-\Gamma}'(0)$ is
the sum of the numbers $P_{\Gamma_\epsilon}'(0)$ over the patterns with $\epsilon_n=1$. A
disconnected $\Gamma_\epsilon$ contributes nothing, and for a connected one
$|P_{\Gamma_\epsilon}'(0)|=\alpha_n(\Gamma_\epsilon)$ by \cite[Theorem~7.3]{GZ}, with all signs
equal to $(-1)^{n-1}$. The proposition
adds which chambers are bounded.

\begin{corollary}\label{cor:bij}
The chambers of $\cD_n$ are in bijection with the ordered set partitions
$(B_1,\dots,B_k)$ of $\{1,\dots,n\}$, and the bounded chambers with those whose
last block is $\{n\}$, that is, with the ordered set partitions of
$\{1,\dots,n-1\}$. So $\cD_n$ has $a(n)$ chambers, of which $a(n-1)$ are
bounded. The bounded chamber of $(B_1,\dots,B_{k})$, an ordered set partition of
$\{1,\dots,n-1\}$, is
\[
\bigl\{t:\ \epsilon_i=(-1)^{k+1-g}\ \text{for } i\in B_g,\quad
|t_i|<|t_j|\ \text{for } i\in B_g,\ j\in B_{g+1},\quad |t_i|<1\ \text{for } i\in B_k\bigr\}.
\]
\end{corollary}

\begin{proof}
For the complete graph, $\Gamma_\epsilon$ is the complete bipartite graph between
the labels of sign $+$ and those of sign $-$. On a chamber with sign pattern
$\epsilon$ the order of $r_i$ and $r_j$ is fixed whenever
$\epsilon_i\ne\epsilon_j$. List the labels by increasing $r$ at a point of the
chamber and merge neighbours of equal sign into blocks. The result is an
ordered set partition whose blocks alternate in sign, with the block of $n$
positive. It does not depend on the point: the block of a label is determined
by the set of labels of the other sign below it. Conversely such an ordered
partition determines $\epsilon$ and the orientation, from each block to all
later blocks of the other sign, and every ordered set partition of
$\{1,\dots,n\}$ carries exactly one alternating sign pattern in which the
block of $n$ is positive. The sinks of the orientation are the labels of the
last block, so by Proposition~\ref{prop:orient} the chamber is bounded if and
only if the last block is $\{n\}$. The conditions between blocks that are not
neighbours follow from those displayed.
\end{proof}

\begin{remark}\label{rem:order}
In the coordinates $r_i=|t_i|$ the closure of the bounded chamber of
$(B_1,\dots,B_k)$ is the order polytope \cite{StanleyPoset} of the poset in which
every element of $B_g$ lies below every element of $B_{g+1}$. Its volume is
$\prod_g|B_g|!\,/(n-1)!$, the number of linear extensions divided by $(n-1)!$;
the linear extensions index a triangulation into simplices of equal volume.
\end{remark}

\section{Proof of the theorems}\label{sec:proof}

Fix a connected graph $\Gamma$ on $\{1,\dots,n\}$ and positive real numbers $m=(m_e)$ on its edges.
We run the argument with these numbers of comparisons; one comparison per edge and the complete graph
are special cases, treated after the proof of Theorem~\ref{thm:sched}. Work in the chart $\theta_n=1$
with coordinates $t=(\theta_1,\dots,\theta_{n-1})$. Let $f_1,\dots,f_N$ be the
linear polynomials of \eqref{eq:DGamma}, with the coordinates $t_1,\dots,t_{n-1}$
first, and let $U\subset\C^{n-1}$ be the complement of $\cD_\Gamma$. For
$\lambda\in\C^N$ consider the closed $1$-form
\[
\eta_\lambda=\sum_{h=1}^N\lambda_h\,\dlog f_h
\]
on $U$. Its zeros are the critical points of the (multivalued) master function
$\prod_hf_h^{\lambda_h}$, and a zero is \emph{nondegenerate} if the Jacobian
matrix of the coefficients of $\eta_\lambda$ is invertible there. For $h>n-1$ let $m_h$ be the number
attached to the edge of the form $f_h$, and let $P_m=\prod_{h>n-1}f_h^{m_h}$. Then
\begin{equation}\label{eq:WP}
W^{\Gamma,m}_i(t,1)=t_i\,\frac{\partial\log P_m}{\partial t_i}\quad(i<n),
\end{equation}
and the last component is determined by $\sum_iW^{\Gamma,m}_i=\sum_em_e$. So we
regard $W^{\Gamma,m}$ as a morphism $U\to\C^{n-1}$, $t\mapsto(W^{\Gamma,m}_i(t,1))_{i<n}$. For
$w\in\C^{n-1}$ put $\lambda(w)=(-w_1,\dots,-w_{n-1},(m_h)_{h>n-1})$. By \eqref{eq:WP},
\begin{equation}\label{eq:eta}
\eta_{\lambda(w)}=\sum_{i<n}\frac{W^{\Gamma,m}_i(t,1)-w_i}{t_i}\,dt_i .
\end{equation}

\begin{lemma}\label{lem:jac}
A point $t\in U$ satisfies $W^{\Gamma,m}(t,1)=w$ if and only if it is a zero of
$\eta_{\lambda(w)}$, and the differential of $W^{\Gamma,m}$ is invertible at $t$ if
and only if the zero is nondegenerate.
\end{lemma}

\begin{proof}
The first claim is \eqref{eq:eta}. At a zero, the derivative of the $i$-th
coefficient with respect to $t_j$ is $t_i^{-1}\,\partial W^{\Gamma,m}_i/\partial t_j$,
so the two Jacobian matrices differ by an invertible diagonal factor.
\end{proof}

\begin{lemma}[Varchenko {\cite[Theorem~(1.2.1)]{Var}}; see {\cite[Theorem~14]{CHKS}}]\label{lem:real}
Let $\lambda\in\R^N$ have all entries positive. Then every zero of
$\eta_\lambda$ on $U$ is real. There is exactly one zero in each bounded chamber
of the real arrangement $\cD_\Gamma$ and none in an unbounded chamber. So
$\eta_\lambda$ has exactly $\beta(\Gamma)$ zeros on $U$, and they are
nondegenerate.
\end{lemma}

\begin{proof}
Let $a_h\in\R^{n-1}$ be the gradient of $f_h$, and let $y=u+iv\in U$ be a zero,
with $u,v\in\R^{n-1}$. Then $\sum_h\lambda_h\langle a_h,v\rangle/f_h(y)=0$. Since
$f_h(y)=f_h(u)+i\langle a_h,v\rangle$, the imaginary part of $1/f_h(y)$ is
$-\langle a_h,v\rangle/|f_h(y)|^2$, and the imaginary part of the equation reads
\[\sum_h\lambda_h\frac{\langle a_h,v\rangle^2}{|f_h(y)|^2}=0 .\]
All terms are nonnegative, so $\langle a_h,v\rangle=0$ for every $h$, and
$v=0$ because the $a_h$ span $\R^{n-1}$.

On a chamber $C$ put $g=\sum_h\lambda_h\log|f_h|$, so that $dg=\eta_\lambda$. The
Hessian of $g$ is
\[-\sum_h\lambda_hf_h^{-2}\,\nabla f_h\nabla f_h^{\mathsf T},\]
which is negative definite because the gradients span $\R^{n-1}$. So $g$ is strictly concave
on $C$, has at most one critical point there, and every critical point is
nondegenerate: at a real point the Hessian of $g$ is the Jacobian matrix of the
coefficients of $\eta_\lambda$. If $C$ is bounded, $g$ tends to $-\infty$ at its boundary and
has a maximum. If $C$ is unbounded, it contains with each point $p$ a ray
$p+sv$, $s\ge0$, for some $v\ne0$. No $f_h$ changes sign on the ray, so each
$|f_h(p+sv)|$ is nondecreasing in $s$, and it is strictly increasing for some $h$,
because the gradients span. Hence the derivative of $g$ at $p$ in the direction
$v$ is positive, and $p$ is not critical.
\end{proof}

\begin{lemma}[generic weights]\label{lem:huh}
There is a nonzero polynomial $F$ on $\C^N$ such that for every
$\lambda\in\Z^N$ with $F(\lambda)\ne0$ the form $\eta_\lambda$ has exactly
$\beta(\Gamma)$ zeros on $U$, all nondegenerate.
\end{lemma}

\begin{proof}
$U$ is the complement of an essential arrangement, so it is a smooth very affine
variety of dimension $n-1$, embedded in the torus $(\C^*)^N$ by $(f_1,\dots,f_N)$.
By Huh's theorem \cite[Theorem~1]{Huh}, for integral $\lambda$ off a
hypersurface the master function has $(-1)^{n-1}\chi_{\mathrm{top}}(U)$ critical
points, all nondegenerate. The Euler characteristic is $\chi_{\cD_\Gamma}(1)$, and
$(-1)^{n-1}\chi_{\cD_\Gamma}(1)=\beta(\Gamma)$ by the facts of Section~\ref{sec:arr}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sched}]
(a) \emph{The degree $\delta$.} At a point $t$ with positive real coordinates the
Jacobian of $W^{\Gamma,m}$ in the coordinates $\log\theta_i$ is the Laplacian of
$\Gamma$ with the positive edge weights $m_{ik}\theta_i\theta_k/(\theta_i+\theta_k)^2$; for a
connected graph its kernel is spanned by the constant vector, so the Jacobian
of the map $U\to\C^{n-1}$ is invertible there. Hence $W^{\Gamma,m}$ is a dominant morphism
between irreducible varieties of the same dimension. Over $\C$ such a morphism
is finite and \'etale over a nonempty Zariski open set $V\subset\C^{n-1}$
\cite[Exercises~II.3.7 and II.3.22, Corollary~III.10.7]{Hartshorne}: there is an integer
$\delta\ge1$ such that every $w\in V$ has exactly $\delta$ preimages, at each of
which the differential is invertible.

\emph{$\delta=\beta(\Gamma)$.} The points $w\in\R^{n-1}$ with all coordinates
negative form a nonempty open subset of $\R^{n-1}$, which is Zariski dense in
$\C^{n-1}$; so one of them, $w^1$, lies in $V$. Since $m$ is positive, the exponent vector
$\lambda(w^1)$ is positive. By Lemmas~\ref{lem:jac} and \ref{lem:real} the fibre over $w^1$ has
exactly $\beta(\Gamma)$ points. Hence $\delta=\beta(\Gamma)$. The witness $w^1$ is not an
attainable expected score: its first $n-1$ coordinates are negative, while $Z_{\Gamma,m}$ lies in the
closed positive orthant.

\emph{Real score vectors.} If $w$ is real with $w_i<0$ for all $i<n$, then $\lambda(w)$ is positive,
and Lemmas~\ref{lem:jac} and~\ref{lem:real} give exactly $\beta(\Gamma)$ solutions in $U$, all real,
one in each bounded chamber of $\cD_\Gamma$, with invertible differential. The chart $\theta_n=1$
identifies $U$ with the complement of the hyperplanes $\theta_i=0$ and $\theta_i+\theta_j=0$
$(ij\in\Gamma)$.

(b) Put $u_i=\log\theta_i$ and $f(u)=\sum_{ij\in\Gamma}m_{ij}\log(e^{u_i}+e^{u_j})$, so
that $W^{\Gamma,m}=\nabla f$. The gradient of the term of the edge $ij$ is a
point of the open segment between $m_{ij}e_i$ and $m_{ij}e_j$. So $\nabla f(u)$
lies in $Z_{\Gamma,m}$, and in its relative interior: the directions $e_i-e_j$
of the edges span the hyperplane $\sum v_i=0$, because $\Gamma$ is connected,
and each of the points can be moved a little along its segment. The Hessian
of $f$ is the weighted Laplacian above, which is positive definite on
$\sum u_i=0$. Hence $f$ is strictly convex on that hyperplane, and $\nabla f$
is injective there and a local diffeomorphism. Since
$\log(e^a+e^b)\ge\max(a,b)$, we have $f(u)\ge\sum_{ij}m_{ij}\max(u_i,u_j)=\max_{z\in Z_{\Gamma,m}}\langle z,u\rangle$. For $w$ in the relative
interior of $Z_{\Gamma,m}$ the function $\max_z\langle z-w,u\rangle$ is positive
for $u\ne0$ on the hyperplane and homogeneous of degree $1$, so it is bounded below by a positive multiple of $|u|$ there.
So $f(u)-\langle w,u\rangle$ has a minimum on the hyperplane, and at the minimum $\nabla f=w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree} and of Theorem~\ref{thm:graph}, except its likelihood statement]
Take $m=1$, so that $W^{\Gamma,m}=W^\Gamma$. Then Theorem~\ref{thm:sched}(a) is the degree statement
of Theorem~\ref{thm:graph}. For the complete graph $W^{\Gamma,m}=W$; the chart $\theta_n=1$ identifies
$U_n$ with $U$, and dropping the last coordinate identifies $H_n$ with $\C^{n-1}$. Since
$\beta(K_n)=a(n-1)$ by Lemma~\ref{lem:bell} or Corollary~\ref{cor:bij}, this gives
Theorem~\ref{thm:degree}. The formula for $\beta(\Gamma)$ and its values are
Proposition~\ref{prop:orient} and Lemma~\ref{lem:signed}. For the last sentence of
Theorem~\ref{thm:graph}, the inverse for a tree is the rational map described after the theorem, and
for a connected graph that is not a tree $\beta(\Gamma)\ge3$, so a rational inverse is excluded as in the
proof of Corollary~\ref{cor:rational}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:allreal}]
Take $\Gamma=K_n$ and $m=1$. If $w$ is real with $w_i<0$ for $i<n$, then $\lambda(w)$ is positive, and
Lemmas~\ref{lem:real} and \ref{lem:jac} give exactly $a(n-1)$ preimages, all real, with
invertible differential. For the second case let $\theta^{-1}$ be the
coordinatewise inverse, an automorphism of $U_n$ that preserves real points. Since
$W(\theta^{-1})=(n-1,\dots,n-1)-W(\theta)$, it maps the preimages of $w$ bijectively onto those of
$w'=(n-1,\dots,n-1)-w$, and $w'_i<0$ for $i<n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ml} and of the likelihood statement of Theorem~\ref{thm:graph}]
Here the numbers of comparisons $m_{ij}=u_{ij}+u_{ji}$ are part of the data and vary with it.
In the chart $\theta_n=1$ the likelihood \eqref{eq:lik}, with the product over the edges
of $\Gamma$, is the master function of $\cD_\Gamma$ with exponents $w_i$ on $t_i$,
$-m_{ij}$ on $t_i+t_j$ and $-m_{in}$ on $t_i+1$. The linear map
$u\mapsto\bigl((w_i)_{i<n},(-m_{e})_{e}\bigr)$ from the data to $\C^N$ is onto. Indeed, write
$u_{ij}=c_e$ and $u_{ji}=m_e-c_e$ for an edge $e=ij$ with $i<j$; for fixed $m$ the vector
$(w_i)_{i\le n}$ is an affine function of $c$ whose linear part is the incidence matrix of an
orientation of $\Gamma$, and deleting the row of the vertex $n$ leaves a matrix of rank $n-1$,
because $\Gamma$ is connected. So the pullback of the polynomial $F$ of
Lemma~\ref{lem:huh} to the space of data is not zero, and for integer data off its zero set
the likelihood has $\beta(\Gamma)$ critical points on $U$, all nondegenerate. Critical
points on $U$ and on the projective complement $U_\Gamma$ correspond: the chart $\theta_n=1$ is
an isomorphism of $U_\Gamma$ onto $U$, since $\theta_n\ne0$ on $U_\Gamma$, and the likelihood is
homogeneous of degree $0$.
\end{proof}

\section{Computations}\label{sec:comp}

The statements were checked by computation in small cases, exact unless said otherwise. Formula
\eqref{eq:chiK} agrees with point counts over four primes for $n\le5$, and Lemma~\ref{lem:bell} holds
for $n\le20$. The fibre of the score map over a rational target, computed with Gr\"obner bases as the
dimension of the quotient algebra, has length $3$ for $n=3$ and $13$ for $n=4$ over the rationals; for
$n=5$ the length is $75$ over the field with $32003$ elements, for the equations reduced modulo that
prime. At a real target with $w_i>n-1$ for $i<n$ all $3$, respectively all $13$, solutions are real,
and at a target inside the permutohedron exactly one is; for $n=3$ the same holds at two targets
outside it. The statements of Example~\ref{ex:three} were checked exactly.

For all $142$ connected graphs on two to six vertices, up to isomorphism, $\beta$ computed from
Lemma~\ref{lem:chi} is the product over the blocks, it equals $|P_\Gamma'(0)|$ when the graph is
bipartite, it equals $1$ exactly for the trees and is at least $3$ otherwise, and it agrees with the
orientation formula of Proposition~\ref{prop:orient}; for all $208$ graphs on one to six vertices, up
to isomorphism, it does not increase when an edge is deleted. For the paths, stars and cycles on at most six
vertices, Lemma~\ref{lem:chi} agrees with point counts and gives the values of
Lemma~\ref{lem:signed}, and the fibre lengths for the path and the star on four vertices and for the
$4$- and $5$-cycles are these values. The bijection of Corollary~\ref{cor:bij} was checked for
$n\le5$, with a linear program deciding boundedness.

For Theorem~\ref{thm:sched}, the fibre length over a rational target equals $\beta(\Gamma)$ for
weighted triangles, a weighted $4$-cycle, path and star, and (over the field with $32003$ elements)
weighted $K_4$ and $K_4$ less an edge; for a weighted triangle, targets inside the zonotope have one
positive solution and a target outside it has none. For Remark~\ref{rem:scaling}, the value
$|\chi(1)|$ was interpolated from point counts for the cycles with $n=3,\dots,6$, with all
coefficients $1$ and with integer coefficients with $\rho\ne1$, and the statement about the minors
was checked for the same $n$, with $\rho$ an indeterminate.

\section{Questions}\label{sec:questions}

Both questions here concern the unit round robin, with one comparison per pair. The first is the
monodromy group of $W:U_n\to H_n$ over the open set where it is finite and \'etale. For generic positive
numbers of comparisons on a $2$-connected graph it is the full symmetric group \cite[Theorem~A]{R}, but
that theorem does not say whether unit numbers are generic, so it does not settle the unit case. For the
unit round robin the group is the symmetric group for $n=3$, as follows, and for $n=4$ and $n=5$
\cite[Proposition~4.18]{R}; we do not know it for $n\ge6$. Let $p_1,p_2,p_3$ be
the probabilities that $1$ beats $2$, that $2$ beats $3$ and that $3$ beats $1$. The score
equations say that $p_i=s+d_i$ with $d_i$ affine in $w$, and the relation
$p_1p_2p_3=(1-p_1)(1-p_2)(1-p_3)$ becomes a cubic equation in $s$ with leading coefficient $2$.
So $W$ is finite and \'etale over the set of $w$ at which the cubic has three distinct roots and
no $p_i$ is $0$ or $1$ at a root. By Example~\ref{ex:three} this set contains the points of the
line $w=(a,a,3-2a)$ near $a=1\pm\tfrac{\sqrt3}2$, other than these two; a small loop around either
of them fixes the symmetric solution and exchanges the other two, and the group is transitive
because $U_3$ is irreducible. The second question is the number of real solutions. By
Corollary~\ref{cor:allreal} and Proposition~\ref{prop:real}, a real score vector has
$a(n-1)$ real preimages beyond the permutohedron in the two directions of the
corollary, and at least one inside it. Inside the permutohedron the positive solution is the only real one
for $n\le10$, and further real solutions occur for every $n\ge11$, their largest number being at least
$3^{\lfloor n/11\rfloor}$ \cite[Theorem~B, Proposition~3.10]{R}. How the number of real solutions varies
between these regions, and how large it can be inside the permutohedron, is open. At the targets of the first case of the corollary the solutions are labelled by
ordered set partitions, and at those of the second case through the inversion
$\theta\mapsto\theta^{-1}$; it would be interesting to follow these labels
along paths of score vectors.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The
author designed and directed the research program. \par
The decision to circulate this note, and the judgment that the process behind it makes the results
worth a referee's time, are the author's; the mathematics itself awaits external verification. The
results are offered as proof candidates pending external review, and no claim in this note should
be treated as established until that review has occurred.

\end{document}